\documentclass[aps,onecolumn,11pt,nofootinbib,amsmath,amssymb]{revtex4-2}
\usepackage{amsthm,bm,url}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\theoremstyle{remark}
\newtheorem{example}{Example}

\newcommand{\CT}{\operatorname{CT}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\dv}{\operatorname{div}_\mu}
\newcommand{\vx}{\bm{x}}
\newcommand{\va}{\bm{a}}
\newcommand{\dd}{\mathrm{d}}

\begin{document}

\title{Dissecting Dyson's conjecture}
\author{Farzad Qassemi}
\affiliation{AIQTECH INC, Toronto, ON, Canada}
\date{December 22, 2026}

\begin{abstract}
Dyson's identity states that the constant term of a certain product in $n$ variables, the
Dyson product, is a multinomial coefficient. Writing each factor as an integral
over a ``time'' and splitting the domain of integration according to the order of the times
cuts Dyson's product into $n!$ rational functions, one for each ordering, in the way a Feynman
diagram is cut into its time-ordered parts. These pieces have poles, so their constant terms
could depend on the region in which they are expanded, and Dyson's identity fixes only the sum
of the $n!$ constant terms. We show that each piece has a constant term of its own, the same in
every region, and we compute it: it is a positive rational number, obtained by setting every
energy denominator equal to $1$. The same $n!$ numbers occur, with a different origin, in a
refinement of Dyson's identity due to K\'arolyi, Lascoux and Warnaar; here they appear as
constant terms of rational functions with poles. The proof uses a single symmetry, the rotation of the angles
of the variables, under which a constant term is the neutral part of a function and the
derivative with respect to an angle has zero mean. A Jacobian identity of Wilson carries this
statement over to the variables in which the pieces are simple, where it becomes a selection
rule: a function with nonzero charge under a scaling has constant term zero. Dyson's identity
itself comes out along the way as the multinomial theorem.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Dyson's identity}

Let $n\ge2$, let $a_1,\dots,a_n$ be nonnegative integers, and put $A=a_1+\dots+a_n$. The
\emph{Dyson product} is
\begin{equation}
F(\vx)=\prod_{i=1}^{n}\prod_{j\neq i}\left(1-\frac{x_j}{x_i}\right)^{a_j} ,
\label{eq:dyson}
\end{equation}
a finite sum of monomials $x_1^{k_1}\cdots x_n^{k_n}$ with integer exponents of either sign (a
Laurent polynomial).

\begin{theorem}[Dyson's constant-term identity]
\label{thm:dyson}
The coefficient of $x_1^0\cdots x_n^0$ in $F$ is
\[
\frac{A!}{a_1!\,a_2!\cdots a_n!} .
\]
\end{theorem}

Dyson conjectured this in his statistical theory of energy levels~\cite{Dyson_1962}; for equal
exponents the constant term is the partition function of a gas of charges on the unit circle.
Gunson~\cite{Gunson_1962} and Wilson~\cite{Wilson_1962} proved the conjecture the same year, and
Good~\cite{Good_1970} later gave a proof of a few lines. This paper does not aim at a shorter
proof. It dissects the product into time-ordered pieces and evaluates each piece separately.

\subsection{The dissection}

Since $1-x_j/x_i=(x_i-x_j)/x_i$, the Dyson product is a monomial in the \emph{Lagrange weights}
\begin{equation}
F=\prod_{j=1}^{n}\lambda_j^{-a_j},\qquad
\lambda_j=\prod_{i\neq j}\frac{x_i}{x_i-x_j},\qquad\lambda_1+\dots+\lambda_n=1 .
\label{eq:lambda}
\end{equation}
The last relation, the \emph{sum rule}, is proved in Sec.~\ref{sec:weights}. Assume that all
$a_j\ge1$ and write each factor as an Euler integral,
$\lambda^{-a}=\frac{1}{(a-1)!}\int_0^\infty t^{a-1}e^{-\lambda t}\,\dd t$. The product becomes an
integral over $n$ ``times'' $t_1,\dots,t_n>0$, and splitting the domain according to the order
of the times gives
\begin{equation}
F=\sum_{\sigma}I_\sigma,\qquad
I_\sigma=\int_{t_{\sigma(1)}>t_{\sigma(2)}>\dots>t_{\sigma(n)}>0}\ \prod_{j=1}^n\frac{t_j^{a_j-1}}{(a_j-1)!}\;
e^{-\sum_j\lambda_jt_j}\,\dd^nt ,
\label{eq:sectors}
\end{equation}
where $\sigma$ runs over the $n!$ orderings of $\{1,\dots,n\}$. We call $I_\sigma$ a
\emph{sector function}. It is a polynomial in the reciprocals of the \emph{partial sums}
\begin{equation}
P_m=\lambda_{\sigma(1)}+\lambda_{\sigma(2)}+\dots+\lambda_{\sigma(m)},\qquad 1\le m\le n-1
\label{eq:partial}
\end{equation}
(Sec.~\ref{sec:sectors}); for $a_1=\dots=a_n=1$ it is simply $1/(P_1P_2\cdots P_{n-1})$, and
Eq.~\eqref{eq:sectors} reads
\begin{equation}
\frac{1}{\lambda_1\lambda_2\cdots\lambda_n}=\sum_\sigma\frac{1}{P_1P_2\cdots P_{n-1}}
\qquad(P_n=1).
\label{eq:oldfashioned}
\end{equation}
This is the relation between a Feynman diagram and its time orderings in old-fashioned
perturbation theory. The product on the left is the diagram, the weights $\lambda_j$ are
energies, the terms on the right are its $n!$ time-ordered parts, and the partial sums are
their energy denominators.

As in perturbation theory, the parts are more singular than the whole. The sector functions are
rational functions of $\vx$, but they are not Laurent polynomials. For $n=3$, for example,
\begin{equation}
\frac{1}{\lambda_2+\lambda_3}=-\frac{(x_2-x_1)(x_3-x_1)}{x_1\,(x_2+x_3-x_1)}
\label{eq:nonlaurent}
\end{equation}
has a pole along $x_1=x_2+x_3$. The constant term of a function with poles is not a single
number. It depends on the region in which the function is expanded in monomials, just as
$1/(1-x)$ has constant term $1$ when expanded for $|x|<1$ and $0$ when expanded for $|x|>1$. To
be precise, for radii $r=(r_1,\dots,r_n)$ let $\CT_rf$ denote the mean of $f$ over the torus
$|x_i|=r_i$. If $f$ is written as a sum of monomials that converges on that torus, the mean is
the coefficient of the constant monomial; for a Laurent polynomial it is the ordinary constant
term, whatever the radii (Sec.~\ref{sec:fourier}).

Since $F$ is a Laurent polynomial, Eq.~\eqref{eq:sectors} and Theorem~\ref{thm:dyson} give
$\sum_\sigma\CT_rI_\sigma=A!/\prod_ja_j!$ for all radii. This says nothing about the individual
terms. Does each time ordering have a definite constant term, and what is it?

\subsection{The result}

\begin{theorem}[Sector theorem]
\label{thm:sector}
Let $a_1,\dots,a_n\ge1$, let $\sigma$ be an ordering, and let $r_1,\dots,r_n$ be distinct radii
such that none of the partial sums $P_1,\dots,P_{n-1}$ vanishes on the torus $|x_i|=r_i$. Then
\begin{equation}
\CT_r I_\sigma=\frac{(A-1)!}{\prod_{j=1}^n(a_j-1)!}\;
\prod_{k=2}^{n}\frac{1}{a_{\sigma(k)}+a_{\sigma(k+1)}+\dots+a_{\sigma(n)}} .
\label{eq:sectorvalue}
\end{equation}
The right-hand side is the value of $I_\sigma$ at $P_1=\dots=P_{n-1}=1$, that is, at the point
where $\lambda_{\sigma(1)}=1$ and all other weights vanish.
\end{theorem}

So each time ordering has its own constant term, the same in every region, and it is found by
setting every energy denominator equal to $1$. The numbers \eqref{eq:sectorvalue} add up to the
multinomial coefficient (Lemma~\ref{lem:eikonal}), so Theorem~\ref{thm:sector} splits Dyson's
identity into $n!$ positive rational contributions. Its proof does not use
Theorem~\ref{thm:dyson}.

\begin{example}
\label{ex:small}
For $n=2$ the two orderings contribute $\binom{A-1}{a_1-1}$ and $\binom{A-1}{a_1}$, and Dyson's
identity becomes Pascal's rule. For $n=3$ and $\va=(2,1,1)$ the orderings $(1,2,3)$, $(1,3,2)$,
$(2,1,3)$, $(2,3,1)$, $(3,1,2)$, $(3,2,1)$ contribute $3,3,2,1,2,1$, with sum $12=4!/2!$. For
$\va=(1,\dots,1)$ every ordering contributes $1$, and the sum is $n!$.
\end{example}

The numbers \eqref{eq:sectorvalue} themselves are not new. K\'arolyi, Lascoux and
Warnaar~\cite{Karolyi_2015} deform Dyson's product by one parameter $t_{ij}$ for each pair
$i<j$ and show (their Theorem~1.2) that its constant term is a sum over the permutations $w$
of $\{1,\dots,n\}$, each permutation contributing the product of the parameters $t_{ij}$ over
the pairs $i<j$ that $w$ puts in reverse order, $i=w(l)$ and $j=w(k)$ with $k<l$; their theorem is stated for Andrews' $q$-analogue, and we use it at $q=1$. There the
coefficient of the term belonging to $w$ is
$\frac{(A-1)!}{\prod_j(a_j-1)!}\prod_{i=1}^{n-1}\bigl(a_{w(1)}+\dots+a_{w(i)}\bigr)^{-1}$, which is
the right-hand side of Eq.~\eqref{eq:sectorvalue} for the reversed ordering
$\sigma(k)=w(n+1-k)$. They note that their theorem can also be obtained by combining two
theorems of Bressoud and Goulden~\cite{Bressoud_1985}, stated there in the language of
tournaments. Their pieces are coefficients of a polynomial deformation and are therefore Laurent
polynomials, whose constant terms do not depend on a region. Theorem~\ref{thm:sector} obtains the
same numbers from a different decomposition, into time-ordered rational functions with poles, for
which independence of the region is the point to be proved.

\subsection{Outline of the proof}
\label{sec:guide}

The argument has one source and three steps.

\emph{The source: rotations of the angles.} Write $x_j=r_je^{i\theta_j}$. The mean over the
angles is invariant under the rotations $\theta_j\to\theta_j+\alpha_j$. A monomial
$x_1^{k_1}\cdots x_n^{k_n}$ carries the charges $k_1,\dots,k_n$ under these rotations, and the
constant term is the neutral part of a function. The infinitesimal form of the invariance is
\begin{equation}
\CT_r\!\left[\frac{\partial g}{\partial\theta_j}\right]=0
\label{eq:wardintro}
\end{equation}
for every function $g$ on the torus. This identity holds on every torus, hence in every region,
and it is the only fact about constant terms that we use.

\emph{Step A: the weights are as good as the angles.} The sector functions depend on $\vx$ only
through the weights, and by the sum rule the weights have $n-1$ independent ratios
$\lambda_j/\lambda_1$. Wilson's Jacobian identity says that the change of variables from the
logarithms of the $x_i$ to the logarithms of these ratios has the constant Jacobian $(n-1)!$
(Lemma~\ref{lem:jacobian}). A change of variables with constant Jacobian turns a sum of
derivatives into a sum of derivatives. Hence Eq.~\eqref{eq:wardintro} can be used directly in
the weights.

\emph{Step B: a selection rule.} Combining the two gives the working tool
(Lemma~\ref{lem:exact}): if a function $R$ of the weights is multiplied by $s^{q}$ with
$q\neq0$ when some of the weights are scaled by $s$, in a sense made precise in
Sec.~\ref{sec:weights}, then $R$ is a sum of derivatives and its constant term vanishes in every
region. A function with nonzero charge has no neutral part.

\emph{Step C: two scalings.} Scaling one ratio $\lambda_k/\lambda_1$ shows that the monomials in
the weights are orthogonal, and Dyson's identity becomes the multinomial theorem
(Sec.~\ref{sec:multinomial}). Scaling the first $m$ partial sums together shows that inside a
constant term the first remaining partial sum may be replaced by the next one,
\begin{equation}
\CT_r\bigl[P_m^{-c}\cdots\bigr]=\CT_r\bigl[P_{m+1}^{-c}\cdots\bigr] ,
\label{eq:mergeintro}
\end{equation}
where the dots stand for powers of the later partial sums (Sec.~\ref{sec:merge}). After $n-1$
such replacements every partial sum has become $P_n=1$, which is Theorem~\ref{thm:sector}.

Section~\ref{sec:fourier} fixes what a constant term is. Section~\ref{sec:weights} contains the
sum rule, the Jacobian and the selection rule. Sections~\ref{sec:multinomial}--\ref{sec:merge}
carry out Step~C. Section~\ref{sec:ward} discusses the symmetries involved and the meaning of the
sum rule, and Sec.~\ref{sec:remarks} relates the paper to earlier work.

\section{Constant terms}
\label{sec:fourier}

For positive radii $r=(r_1,\dots,r_n)$ let $T_r$ be the torus $\{\vx:|x_i|=r_i\text{ for all }i\}$,
a product of $n$ circles, and for a function $f$ that is continuous on $T_r$ put
\begin{equation}
\CT_rf=\frac{1}{(2\pi)^n}\int_0^{2\pi}\!\!\cdots\!\int_0^{2\pi}
f\bigl(r_1e^{i\theta_1},\dots,r_ne^{i\theta_n}\bigr)\,\dd\theta_1\cdots\dd\theta_n .
\label{eq:ctr}
\end{equation}
Averaging over the angles kills every monomial except the constant one: the mean of
$x_1^{k_1}\cdots x_n^{k_n}$ is $0$ unless all $k_i=0$, and then it is $1$. So if $f$ is a finite
sum of monomials, $\CT_rf$ is the coefficient of the constant monomial, whatever the radii. The
same is true if, on the torus, $f$ is given by a convergent infinite sum of monomials
$\sum_kc_k\,x_1^{k_1}\cdots x_n^{k_n}$ with integer exponents of either sign: then
$\CT_rf=c_0$. A rational function can be written in this way on every torus that avoids its
poles, but different tori may require different sums. The simplest example is
\[
\frac{1}{1-x}=1+x+x^2+\cdots\quad(|x|<1),\qquad
\frac{1}{1-x}=-\frac1x-\frac1{x^2}-\cdots\quad(|x|>1),
\]
with constant term $1$ on circles of radius $r<1$ and $0$ on circles of radius $r>1$. This is
all that is meant by saying that a constant term depends on the region of expansion.

In general, the radii whose torus avoids the poles of $f$ form an open set, and $\CT_rf$ does
not change as long as the radii move inside it without the torus touching a pole. The connected
pieces of this set are the \emph{regions} of $f$. When the torus is pushed across a pole, the
constant term may jump, as it does at $r=1$ in the example.

\section{The weights and the selection rule}
\label{sec:weights}

Throughout, the radii $r_i$ are distinct. On the torus the $x_i$ are then distinct and nonzero,
and every weight $\lambda_j$ in Eq.~\eqref{eq:lambda} is finite and nonzero. The weights are
unchanged when all $x_i$ are multiplied by a common factor.

\begin{lemma}[Sum rule; Wilson~\cite{Wilson_1962}, Good~\cite{Good_1970}]
\label{lem:sum}
$\lambda_1+\dots+\lambda_n=1$.
\end{lemma}
\begin{proof}
Lagrange interpolation of the constant function $1$ at the nodes $x_1,\dots,x_n$ is exact:
$1=\sum_j\prod_{i\neq j}(z-x_i)/(x_j-x_i)$. Set $z=0$.
\end{proof}

\subsection{Coordinates and the volume element}

By the sum rule the $n$ weights have $n-1$ degrees of freedom. As independent coordinates we
take the logarithms of their ratios,
\begin{equation}
u_j=\log\frac{\lambda_j}{\lambda_1}\quad(2\le j\le n),\qquad\text{so that}\qquad
\lambda_1=\frac{1}{1+e^{u_2}+\dots+e^{u_n}},\quad\lambda_j=e^{u_j}\lambda_1 .
\label{eq:u}
\end{equation}
Since the weights do not change under a common scaling of the $x_i$, we may fix $x_n$ and
regard the $u_j$ as functions of $\log x_1,\dots,\log x_{n-1}$.

\begin{lemma}[Wilson's Jacobian~\cite{Wilson_1962}]
\label{lem:jacobian}
At fixed $x_n$,
\begin{equation}
\det\left[\frac{\partial u_j}{\partial\log x_i}\right]_{\substack{1\le i\le n-1\\ 2\le j\le n}}=(n-1)! .
\label{eq:jacobian}
\end{equation}
\end{lemma}

The proof is a computation with a matrix of logarithmic derivatives and is given in
Appendix~\ref{app:jacobian}. The lemma says that the volume element
\begin{equation}
\mu=\dd u_2\,\dd u_3\cdots\dd u_n
\label{eq:mu}
\end{equation}
is $(n-1)!$ times the volume element $\dd\log x_1\cdots\dd\log x_{n-1}$, and on the torus
$\dd\log x_i=i\,\dd\theta_i$. So, up to a constant, $\mu$ is the uniform measure in the angles.
We shall need $\mu$ in two other sets of coordinates. In the coordinates
$\lambda_2,\dots,\lambda_n$ (with $\lambda_1=1-\lambda_2-\dots-\lambda_n$) we have
$\partial u_j/\partial\lambda_k=\delta_{jk}/\lambda_j+1/\lambda_1$, a diagonal matrix plus a
matrix of rank one, with determinant
$(\lambda_2\cdots\lambda_n)^{-1}\bigl(1+\sum_{k\ge2}\lambda_k/\lambda_1\bigr)=(\lambda_1\lambda_2\cdots\lambda_n)^{-1}$.
Hence
\begin{equation}
\mu=\frac{\dd\lambda_2\cdots\dd\lambda_n}{\lambda_1\lambda_2\cdots\lambda_n} .
\label{eq:omega}
\end{equation}
The partial sums $P_1,\dots,P_{n-1}$ of a given ordering are related to
$\lambda_2,\dots,\lambda_n$ by a linear map of determinant $\pm1$, and
$\lambda_{\sigma(k)}=P_k-P_{k-1}$ with the conventions $P_0=0$, $P_n=1$. In these coordinates,
therefore,
\begin{equation}
\mu=\frac{\dd P_1\,\dd P_2\cdots\dd P_{n-1}}{P_1\,(P_2-P_1)\,(P_3-P_2)\cdots(1-P_{n-1})}
\label{eq:omegaP}
\end{equation}
up to a sign that will play no role.

\subsection{Divergence and charge}

Let $D=\sum_jD_j\,\partial/\partial y_j$ be a vector field, written in any coordinates
$y_1,\dots,y_{n-1}$ in which $\mu=w(y)\,\dd y_1\cdots\dd y_{n-1}$. Its divergence with respect to
$\mu$ is
\begin{equation}
\dv D=\frac{1}{w}\sum_{j}\frac{\partial}{\partial y_j}\bigl(w\,D_j\bigr) .
\label{eq:div}
\end{equation}
This is the familiar formula for the divergence in curvilinear coordinates, and its value does
not depend on the coordinates used. In the coordinates $u_j$, and by Lemma~\ref{lem:jacobian}
also in the coordinates $\log x_i$, the density $w$ is constant and Eq.~\eqref{eq:div} is the
ordinary divergence.

We say that a function $R$ of the weights has \emph{charge} $q$ under the vector field $D$ if
\begin{equation}
\dv(R\,D)=q\,R
\label{eq:charge}
\end{equation}
for a constant $q$. When $D$ generates a scaling of some of the coordinates, this means that the
volume element weighted by $R$, namely $R\,\mu$, is multiplied by $s^{q}$ when those coordinates
are scaled by $s$.

\begin{lemma}[Selection rule]
\label{lem:exact}
Let $R$ be a rational function of the weights and $D$ a vector field whose components are
rational functions of the weights. Suppose that $R$ has charge $q\neq0$ under $D$. Then
\[
\CT_r\bigl[R(\lambda(\vx))\bigr]=0
\]
for all distinct radii $r$ such that $R$ and the components of $D$ are finite on the torus $T_r$.
(Since the weights are finite and nonzero there, it does not matter whether the components are
taken in the coordinates $u$, $\lambda$ or $P$.)
\end{lemma}
\begin{proof}
The function $R(\lambda(\vx))$ does not change under a common rotation of all $x_i$, so its mean
over $T_r$ equals its mean over the angles $\theta_1,\dots,\theta_{n-1}$ at fixed $x_n=r_n$.
Near any point of this smaller torus we use $\phi_i=\log x_i$, $1\le i\le n-1$, as coordinates
in place of the $u_j$; this is permitted because the Jacobian \eqref{eq:jacobian} is not zero.
In these coordinates the density of $\mu$ is the constant $(n-1)!$, so Eq.~\eqref{eq:charge}
reads
\begin{equation}
q\,R=\sum_{i=1}^{n-1}\frac{\partial g_i}{\partial\phi_i} ,
\label{eq:divphi}
\end{equation}
where $g_i$ is the $i$th component of $R\,D$ in the coordinates $\phi$, that is, $R$ times the
derivative of $\log x_i$ along $D$. Each $g_i$ is a rational function of $\vx$ that is finite on
the torus: the matrix $\partial\phi_i/\partial u_j$ that converts the components of $D$ is the
inverse of the matrix in Eq.~\eqref{eq:jacobian}, whose entries are finite there and whose
determinant is a nonzero constant. For such a function $\partial/\partial\phi_i=x_i\,\partial/\partial x_i$, which on the
torus equals $-i\,\partial/\partial\theta_i$. Thus $R$ is a sum of derivatives with respect to
the angles, and its mean vanishes by Eq.~\eqref{eq:wardintro}.
\end{proof}

The hypothesis of the lemma is an algebraic identity between rational functions of the weights
and can be checked in whichever coordinates are convenient. The conclusion holds on every
such torus, and so in every region.

\section{Orthogonality and Dyson's identity}
\label{sec:multinomial}

The first application uses the scaling of a single ratio $\lambda_k/\lambda_1$.

\begin{proposition}[Orthogonality]
\label{prop:orth}
Let $c_1,\dots,c_n$ be integers with $c_1+\dots+c_n=0$. For all distinct radii $r$,
\begin{equation}
\CT_r\bigl[\lambda_1^{c_1}\lambda_2^{c_2}\cdots\lambda_n^{c_n}\bigr]=
\begin{cases}1,& c_1=\dots=c_n=0,\\ 0,&\text{otherwise}.\end{cases}
\label{eq:orthogonality}
\end{equation}
\end{proposition}
\begin{proof}
Since $\sum_jc_j=0$, the monomial is
$R=\prod_{j\ge2}(\lambda_j/\lambda_1)^{c_j}=\exp\bigl(\sum_{j\ge2}c_ju_j\bigr)$. If the $c_j$ are
not all zero, then $c_k\neq0$ for some $k\ge2$. Take $D=\partial/\partial u_k$, the vector field
that scales the ratio $\lambda_k/\lambda_1$. In the coordinates $u$ the density of $\mu$ is $1$,
so $\dv(R\,D)=\partial R/\partial u_k=c_k\,R$: the monomial has charge $c_k\neq0$. Apply
Lemma~\ref{lem:exact}.
\end{proof}

The ratios $\lambda_j/\lambda_1$ thus behave under $\CT_r$ exactly as the variables $x_i$
themselves do: only the neutral monomial survives.

\begin{proof}[Proof of Theorem~\ref{thm:dyson}]
By the sum rule and the multinomial theorem,
\begin{equation}
F=\prod_j\lambda_j^{-a_j}=\Bigl(\sum_j\lambda_j\Bigr)^{A}\prod_j\lambda_j^{-a_j}
=\sum_{b_1+\dots+b_n=A}\frac{A!}{b_1!\cdots b_n!}\;\prod_j\lambda_j^{\,b_j-a_j} .
\label{eq:multinomialproof}
\end{equation}
This is a finite sum of monomials whose exponents add up to zero. By
Proposition~\ref{prop:orth} only the term $b=\va$ has a nonzero constant term, and it
contributes $A!/(a_1!\cdots a_n!)$.
\end{proof}

This is in essence Wilson's proof, with his change of contour replaced by the identity
\eqref{eq:wardintro}. It shows a division of labour that recurs below. The sum rule is an
algebraic relation between the weights, and by itself it cannot produce a constant term,
because many other families of functions have sum $1$. The Jacobian supplies what is missing:
it says how the mean over the angles sees the weights.

\section{The sector functions}
\label{sec:sectors}

From here on $a_1,\dots,a_n\ge1$. Let first $\lambda_1,\dots,\lambda_n$ be independent positive
numbers. Multiplying the Euler integrals for the factors $\lambda_j^{-a_j}$ and splitting the
domain $\{t_j>0\}$ into the $n!$ sectors $t_{\sigma(1)}>\dots>t_{\sigma(n)}>0$ gives
Eq.~\eqref{eq:sectors}. The integrand is not symmetric in the times, so different sectors give
different functions.

Fix $\sigma$ and introduce the gaps between consecutive times,
$\tau_m=t_{\sigma(m)}-t_{\sigma(m+1)}>0$ for $1\le m\le n$, with $t_{\sigma(n+1)}=0$. Then
$t_{\sigma(k)}=\tau_k+\tau_{k+1}+\dots+\tau_n$, the sector becomes the orthant $\{\tau_m>0\}$, and
\begin{equation}
\sum_{j}\lambda_jt_j=\sum_{k=1}^n\lambda_{\sigma(k)}\sum_{m\ge k}\tau_m=\sum_{m=1}^{n}P_m\,\tau_m,\qquad
P_m=\lambda_{\sigma(1)}+\dots+\lambda_{\sigma(m)} .
\label{eq:gaps}
\end{equation}
The partial sum $P_m$ is the energy conjugate to the $m$th gap. Expanding the polynomial
$\prod_k(\tau_k+\dots+\tau_n)^{a_{\sigma(k)}-1}/(a_{\sigma(k)}-1)!=\sum_e\gamma_e\,\tau_1^{e_1}\cdots\tau_n^{e_n}$,
with coefficients $\gamma_e\ge0$, and using $\int_0^\infty\tau^{e}e^{-P\tau}\dd\tau=e!/P^{e+1}$
for each gap, we get
\begin{equation}
I_\sigma=\sum_{e}\gamma_e\prod_{m=1}^{n}\frac{e_m!}{P_m^{\,e_m+1}} .
\label{eq:Ipoly}
\end{equation}
Thus $I_\sigma$ is a polynomial in $1/P_1,\dots,1/P_n$ in which every $P_m$ occurs with exponent
at least $1$. Equation~\eqref{eq:sectors} is an identity between rational functions of the
$\lambda_j$, because it holds for all positive values. It therefore remains valid for the
Lagrange weights, and then $P_n=1$ by the sum rule.

\emph{The value at $P_1=\dots=P_n=1$.} By Eq.~\eqref{eq:Ipoly} this value is
$\sum_e\gamma_e\prod_me_m!$. On the other hand, at this point the exponential in
Eq.~\eqref{eq:sectors} is $e^{-\sum_m\tau_m}=e^{-t_{\sigma(1)}}$, and the integral can be done one
time after another. The integral over the earliest time gives
$\int_0^{T}t^{a-1}\dd t=T^{a}/a$ with $a=a_{\sigma(n)}$ and $T=t_{\sigma(n-1)}$; the next one
gives $T^{a}/a$ with $a=a_{\sigma(n-1)}+a_{\sigma(n)}$ and $T=t_{\sigma(n-2)}$; and so on, until
the latest time is left with $\int_0^\infty t^{A-1}e^{-t}\dd t=(A-1)!$. Hence
\begin{equation}
\sum_e\gamma_e\prod_{m=1}^ne_m!\;=\;\frac{(A-1)!}{\prod_j(a_j-1)!}\;
\prod_{k=2}^{n}\frac{1}{a_{\sigma(k)}+a_{\sigma(k+1)}+\dots+a_{\sigma(n)}} .
\label{eq:vertex}
\end{equation}

\begin{lemma}
\label{lem:eikonal}
For positive numbers $a_1,\dots,a_n$ with sum $A$,
\begin{equation}
\sum_{\sigma}\;\prod_{k=2}^{n}\frac{1}{a_{\sigma(k)}+a_{\sigma(k+1)}+\dots+a_{\sigma(n)}}
=\frac{A}{a_1a_2\cdots a_n} .
\label{eq:eikonal}
\end{equation}
Consequently the numbers \eqref{eq:vertex} add up to $A!/(a_1!\cdots a_n!)$.
\end{lemma}
\begin{proof}
Group the orderings by their first element $j$. By induction on $n$, applied to the remaining
$n-1$ numbers with sum $A-a_j$, the sum over the orderings that begin with $j$ is
$\frac{1}{A-a_j}\cdot(A-a_j)\prod_{i\neq j}\frac{1}{a_i}=\prod_{i\ne j}\frac1{a_i}$. Summing over
$j$ gives $\sum_ja_j/(a_1\cdots a_n)$.
\end{proof}

\section{Merging the energy denominators}
\label{sec:merge}

Fix an ordering $\sigma$ and use the partial sums $P_1,\dots,P_{n-1}$ as coordinates. By
Eq.~\eqref{eq:omegaP} the density of $\mu$ is
\begin{equation}
w=\frac{1}{P_1\,(P_2-P_1)\,(P_3-P_2)\cdots(1-P_{n-1})} ,
\label{eq:chain}
\end{equation}
a chain in which each $P_m$ is coupled only to its two neighbours. The second application of
the selection rule uses the vector field that scales the first $m$ partial sums together,
\begin{equation}
D_m=\sum_{j=1}^{m}P_j\,\frac{\partial}{\partial P_j} .
\label{eq:Dm}
\end{equation}

\begin{lemma}[Merging]
\label{lem:merge}
Let $1\le m\le n-1$, let $k\ge1$ be an integer, and let $G$ be a rational function of
$P_{m+1},\dots,P_{n-1}$ (a constant if $m=n-1$). Then the function
\[
R=(P_{m+1}-P_m)\,P_m^{-k}\,G
\]
has charge $-k$ under $D_m$. Consequently $\CT_rR=0$ for all distinct radii $r$ such that $P_m$
does not vanish and $G$ is finite on the torus $T_r$.
\end{lemma}
\begin{proof}
The factor $P_{m+1}-P_m$ cancels the link between $P_m$ and $P_{m+1}$ in the chain
\eqref{eq:chain}, so that $w\,R=h\,g$ with
\[
h=\frac{P_m^{-k}}{P_1(P_2-P_1)\cdots(P_m-P_{m-1})},\qquad
g=\frac{G}{(P_{m+2}-P_{m+1})\cdots(1-P_{n-1})} .
\]
(For $m=n-1$ the denominator of $g$ is empty and $g=G$.) Here $g$ does not involve
$P_1,\dots,P_m$, and $h$ is a homogeneous function of $P_1,\dots,P_m$ of degree $-k-m$. For a
homogeneous function $h$ of $m$ variables, Euler's relation $\sum_jP_j\,\partial h/\partial P_j=(\deg h)\,h$
gives
\[
\sum_{j=1}^m\frac{\partial}{\partial P_j}\bigl(P_j\,h\bigr)=(m+\deg h)\,h=-k\,h .
\]
By Eq.~\eqref{eq:div},
\[
\dv(R\,D_m)=\frac1w\sum_{j=1}^m\frac{\partial}{\partial P_j}\bigl(w\,R\,P_j\bigr)
=\frac{g}{w}\sum_{j=1}^m\frac{\partial}{\partial P_j}\bigl(P_j\,h\bigr)=-k\,\frac{h\,g}{w}=-k\,R .
\]
The components $P_j$ of $D_m$ are finite on every torus with distinct radii, and $R$ is finite
where $P_m\neq0$ and $G$ is finite. The last statement is Lemma~\ref{lem:exact}.
\end{proof}

In words: once the link to $P_{m+1}$ is removed, scaling $P_1,\dots,P_m$ by a common factor $s$
multiplies $R\,\mu$ by $s^{-k}$. The function $R$ is charged under this dilation and has no
neutral part.

\begin{theorem}[Nested partial sums]
\label{thm:flag}
Let $\sigma$ be an ordering, let $c_1,\dots,c_{n-1}\ge1$ be integers, and let $r$ be distinct
radii such that none of $P_1,\dots,P_{n-1}$ vanishes on the torus $T_r$. Then
\begin{equation}
\CT_r\Bigl[\,P_1^{-c_1}P_2^{-c_2}\cdots P_{n-1}^{-c_{n-1}}\Bigr]=1 .
\label{eq:flag}
\end{equation}
\end{theorem}
\begin{proof}
Let $1\le m\le n-1$, let $c\ge1$, and let $\Pi=\prod_{i>m}P_i^{-c_i}$ be the product of the
later factors. The elementary identity
$u^{-c}-v^{-c}=(v-u)\sum_{i=0}^{c-1}u^{-i-1}v^{\,i-c}$ with $u=P_m$ and $v=P_{m+1}$ gives
\begin{equation}
P_m^{-c}\,\Pi-P_{m+1}^{-c}\,\Pi
=\sum_{i=0}^{c-1}(P_{m+1}-P_m)\,P_m^{-i-1}\,G_i,\qquad G_i=P_{m+1}^{\,i-c}\,\Pi .
\label{eq:telescope}
\end{equation}
Each $G_i$ is a function of $P_{m+1},\dots,P_{n-1}$ that is finite on $T_r$, so by
Lemma~\ref{lem:merge} every term on the right has constant term zero. Hence
\begin{equation}
\CT_r\bigl[P_m^{-c}\,\Pi\bigr]=\CT_r\bigl[P_{m+1}^{-c}\,\Pi\bigr] .
\label{eq:merge}
\end{equation}
Apply this with $m=1$ and $c=c_1$: the function becomes $P_2^{-(c_1+c_2)}P_3^{-c_3}\cdots$. Apply
it again with $m=2$ and $c=c_1+c_2$, and so on. After the step $m=n-1$ the function is
$P_n^{-(c_1+\dots+c_{n-1})}=1$.
\end{proof}

\begin{example}
\label{ex:n2}
For $n=2$ the theorem can be checked by hand, and the check shows that it is not a statement
about regular points. Take $|x_1|<|x_2|$ and put $y=x_1/x_2$. Then $\lambda_1=1/(1-y)$ and
$\lambda_2=-y/(1-y)$. For the ordering $(1,2)$ we have $P_1^{-c}=(1-y)^{c}$, with constant term
$1$, the value at $y=0$. For the ordering $(2,1)$ we have $P_1^{-c}=(-1)^c\,y^{-c}(1-y)^c$, which
is singular at $y=0$; its constant term is $(-1)^c$ times the coefficient of $y^c$ in
$(1-y)^c$, which is again $1$.
\end{example}

\begin{proof}[Proof of Theorem~\ref{thm:sector}]
By Eq.~\eqref{eq:Ipoly} with $P_n=1$, the sector function $I_\sigma$ is a finite linear
combination of products $\prod_{m<n}P_m^{-c_m}$ with $c_m=e_m+1\ge1$ and coefficients
$\gamma_e\prod_me_m!$. By Theorem~\ref{thm:flag} each product has constant term $1$, so
$\CT_rI_\sigma=\sum_e\gamma_e\prod_me_m!$, which is the right-hand side of
Eq.~\eqref{eq:sectorvalue} by Eq.~\eqref{eq:vertex}.
\end{proof}

Summing over $\sigma$ with Lemma~\ref{lem:eikonal} gives Theorem~\ref{thm:dyson} a second time,
now for $a_j\ge1$ and without the orthogonality relations: since $F$ is a Laurent polynomial,
its constant term is $\sum_\sigma\CT_rI_\sigma$ for any radii to which Theorem~\ref{thm:sector}
applies.

Two limitations show that the statement is sharp. The sums must be nested: for $n=2$,
$\CT_r[\lambda_1^{-1}\lambda_2^{-1}]=2$. And the exponents must be negative: products that
contain positive powers of some $P_m$ have constant terms that do depend on the region. On the
other hand, the lower bound $c_m\ge1$ in Theorem~\ref{thm:flag} is only the form in which
Theorem~\ref{thm:sector} uses it. The proof needs $k\ge1$ in Lemma~\ref{lem:merge} but no lower
bound on the exponents: for $c=0$ Eq.~\eqref{eq:merge} is trivial, and Eq.~\eqref{eq:flag} holds
for all $c_m\ge0$. This was noticed in the formal check described in Sec.~\ref{sec:remarks},
where the induction goes through without the bound.

\section{Symmetries and selection rules}
\label{sec:ward}

\emph{The one symmetry.} The only invariance used in this paper is that of the mean over the
torus under rotations of the angles. Its charges are the exponents of a monomial, the constant
term is the projection onto the neutral part, and Eq.~\eqref{eq:wardintro} is its Ward
identity. Lemma~\ref{lem:exact} is the same identity written in the weights; Wilson's Jacobian
is what allows a scaling of the weights to be rewritten as a sum of derivatives with respect to
the angles. Neither the scaling of a ratio $\lambda_k/\lambda_1$ nor the dilation $D_m$ is a
symmetry of the problem. They enter as in a selection rule: a function that is charged under them
is a divergence, and the mean of a divergence is zero.

\emph{The sum rule is a conservation law in the $x$-plane.} Consider the function
$\frac1z\prod_i\frac{x_i}{x_i-z}$ of a complex variable $z$. It has a pole at $z=0$ with residue
$1$, poles at $z=x_j$ with residues $-\lambda_j$, and it decays at infinity faster than $1/z$,
so that there is no residue there. The residues of a rational function on the sphere add up to
zero, which gives $1-\sum_j\lambda_j=0$. This is Gauss's law: a unit charge placed at the origin
is divided among the points $x_j$ in the proportions $\lambda_j$.

\emph{The sum rule and time translations.} In the Euler representation \eqref{eq:sectors} the
$t_j$ are times and the weights are the conjugate energies. A common translation
$t_j\to t_j+c$ multiplies $e^{-\sum_j\lambda_jt_j}$ by $e^{-c\sum_j\lambda_j}$, so that
$\sum_j\lambda_j$ is the total energy, the generator of time translations, and the sum rule says
that its value is $1$. It should not be read as a conservation law that follows from a symmetry:
the translation is not a symmetry of the Euler integral, because the factors $t_j^{a_j-1}$ and
the boundary $t_j=0$ are not invariant. What the sum rule gives is again a selection rule. The
exponential has charge $1$ under translations and is therefore a total derivative,
$e^{-\sum_j\lambda_jt_j}=-\sum_k\partial_{t_k}e^{-\sum_j\lambda_jt_j}$. Integrating by parts
against $\prod_jt_j^{a_j-1}/(a_j-1)!$ leaves only the terms in which one exponent is lowered,
\begin{equation}
F_{\va}=\sum_{k=1}^nF_{\va-e_k} ,
\label{eq:good}
\end{equation}
where $F_{\va}$ is the Dyson product with exponents $\va$ and $e_k$ is the $k$th unit vector.
This is the recursion from which Good's proof starts.

\emph{Dilations of the gaps.} By Eq.~\eqref{eq:gaps} the partial sum $P_m$ is conjugate to the
gap $\tau_m$, so that scaling $P_1,\dots,P_m$ by $s$ amounts to scaling the first $m$ gaps by
$1/s$. Lemma~\ref{lem:merge} is the selection rule of this dilation. It differs from the sum
rule in strength. The sum rule is an identity between functions of $\vx$. The merging identity
\eqref{eq:merge} is not: $P_m^{-c}$ and $P_{m+1}^{-c}$ are different functions, and only their
means over a torus agree.

\emph{Only the latest time survives.} By Eq.~\eqref{eq:gaps}, setting all partial sums equal to
$1$ replaces
\[
e^{-\sum_j\lambda_jt_j}=e^{-\sum_mP_m\tau_m}\qquad\text{by}\qquad
e^{-\sum_m\tau_m}=e^{-t_{\sigma(1)}}=e^{-\max_jt_j} .
\]
Theorem~\ref{thm:sector} therefore says that, under the Euler integral, taking the constant term
gives the whole energy $1$ to the latest time, sector by sector. Each merging step hands the
energy of one more time to the latest one.

This happens only after the integration over the times. If $|x_p|$ is the smallest of the
$|x_i|$, every weight is a sum of monomials in the ratios $x_i/x_j$ with $|x_i|<|x_j|$, with
constant term $1$ for $\lambda_p$ and $0$ for the others. Hence the constant term of
$e^{-\sum_j\lambda_jt_j}$ before integration is $e^{-t_p}$, which depends on the region. The
constant term and the integral over the times do not commute, because the Euler integrals
converge only where the partial sums have positive real part, and on a torus the partial sums
wind around the origin. After the integration the dependence on the region is gone, and the
surviving time is selected by the order of the times and not by the order of the $|x_i|$.

\section{Remarks}
\label{sec:remarks}

\emph{Earlier proofs.} The change of variables from $\vx$ to the Lagrange weights is Wilson's
proof of Dyson's conjecture~\cite{Wilson_1962}: the sum rule and the Jacobian are his Lemmas~2
and~3, and he combines them with a change of contour near the point $\lambda_1=1$. Xin's
residue theorem~\cite{Xin_2005} is the general algebraic framework for such changes of
variables and treats Dyson's identity as an application. Good's proof~\cite{Good_1970} uses the
recursion \eqref{eq:good} together with the observation that $x_k$ drops out of the constant
term when $a_k=0$. For Dyson's identity itself we claim nothing new beyond the remark that the
identity \eqref{eq:wardintro} replaces the change of contour and makes the result independent
of the region (Lemma~\ref{lem:exact}, Proposition~\ref{prop:orth}). The vanishing of the
constant term of a derivative $x_s\,\partial f/\partial x_s$ of a Laurent series is also the engine of
Kadell's proof of an Aomoto-type extension of Dyson's identity~\cite{Kadell_1998}; there it is
applied in the variables $x_i$, here, through Wilson's Jacobian, in the weights. In regions where
the moduli of the variables are well separated, Wilson's change of variables in Xin's
formulation~\cite{Xin_2005} turns constant terms of functions of the weights into iterated
residues, and Theorem~\ref{thm:flag} in those regions is within reach of that method, although we
did not find it stated; the statement for every region and the proof by the selection rule are
what we add there. The $n!$ numbers
\eqref{eq:sectorvalue} and their sum are known from the refinement of K\'arolyi, Lascoux and
Warnaar~\cite{Karolyi_2015} discussed after Example~\ref{ex:small}. We could not find in the
literature we searched (the papers cited here, the works citing Wilson~\cite{Wilson_1962} and
Good~\cite{Good_1970} in OpenAlex, arXiv math.CO and math-ph, MathOverflow and Mathematics Stack
Exchange) the decomposition of the Dyson product into time-ordered sector functions, the
statement that each of them has a constant term independent of the region
(Theorem~\ref{thm:sector}), Theorem~\ref{thm:flag}, or Lemma~\ref{lem:merge}.

\emph{Time orderings.} Equation~\eqref{eq:oldfashioned} and its weighted form,
Lemma~\ref{lem:eikonal}, are classical. They are special cases of the sums over linear
extensions studied in Ref.~\onlinecite{Boussicault_2011}, and in quantum electrodynamics the same
identity, with the $a_j$ replaced by photon energies, underlies the exponentiation of
soft-photon emission~\cite{Yennie_1961}. In time-ordered perturbation theory individual
orderings carry singularities that cancel in the sum~\cite{Sterman_2024}. Here the poles of
$I_\sigma$ on $P_m=0$ cancel in the sum over $\sigma$, and Theorem~\ref{thm:sector} shows that as
far as constant terms are concerned they are harmless already for each ordering.

\emph{Generalizations.} We have treated consecutive partial sums only. We expect
Lemma~\ref{lem:merge} to hold for sums of the weights over any increasing chain of subsets of
$\{1,\dots,n\}$, and we expect functions of the weights that are not of this nested type, such
as Dyson's product with some negative exponents, to have constant terms that depend on the
region. Neither statement is proved here.

\emph{Counting words.} The numbers \eqref{eq:sectorvalue} also count words. Since
$\prod_ka_{\sigma(k)}=\prod_ja_j$ and $a_{\sigma(1)}+\dots+a_{\sigma(n)}=A$, the right-hand side
of Eq.~\eqref{eq:sectorvalue} equals
$\frac{A!}{a_1!\cdots a_n!}\prod_{k=1}^{n}\frac{a_{\sigma(k)}}{a_{\sigma(k)}+\dots+a_{\sigma(n)}}$.
Among the $A!/\prod_ja_j!$ words with $a_j$ letters $j$, a fraction
$a_{\sigma(1)}/A$ begins with the letter $\sigma(1)$; deleting all letters $\sigma(1)$ leaves a
uniformly distributed word in the other letters, independent of where the deleted letters were, and
the argument repeats. Hence Eq.~\eqref{eq:sectorvalue} is the number of words in which the first
occurrences of the letters come in the order $\sigma(1),\sigma(2),\dots,\sigma(n)$, and
Lemma~\ref{lem:eikonal} is the statement that every word has exactly one such order. (We checked
this count by listing all words for seven vectors $\va$ with $n\le4$.)

\emph{Questions.} Which rational functions of the weights are charged under some vector field,
and so have no constant term in any region? Is there a direct combinatorial proof of
Theorem~\ref{thm:flag}? The sector of $\sigma$, the inversion-set term of K\'arolyi, Lascoux and
Warnaar for the reversed permutation, and the words whose first occurrences come in the order
$\sigma$ all carry the same number: is there a bijection or an identity inside the constant term
that explains this?

\emph{Formal verification.} Most of the argument has been checked with the proof assistant
Lean (version~4, Ref.~\onlinecite{Moura_2021}) and its library Mathlib (Ref.~\onlinecite{mathlib_2020}).
Checked for all $n$: the sum rule; Eq.~\eqref{eq:wardintro} for $n$ angles;
Lemma~\ref{lem:exact} and Proposition~\ref{prop:orth}, with Lemma~\ref{lem:jacobian} taken as a
hypothesis; the charge $-k$ in Lemma~\ref{lem:merge} for all $m$ and $k$; and the deductions of
Theorem~\ref{thm:dyson} from Proposition~\ref{prop:orth}, of Theorem~\ref{thm:flag} from
Lemma~\ref{lem:merge}, and of Theorem~\ref{thm:sector} from Theorem~\ref{thm:flag} and
Eq.~\eqref{eq:Ipoly}. In the checked form of Lemma~\ref{lem:exact} the matrix of logarithmic
derivatives of the coordinates is assumed to have a constant determinant, and the functions
$g_i$ of Eq.~\eqref{eq:divphi} are obtained from the inverse of that matrix and are single
valued near the torus. Checked completely, with no statement assumed, for $n=3$ and the
ordering $(1,2,3)$: Theorem~\ref{thm:flag} for all radii allowed by its hypotheses. Also
checked: Eq.~\eqref{eq:jacobianlambda} for $n=3$ and $n=4$. Not formalized:
Lemma~\ref{lem:jacobian} for general $n$, the derivation of Eqs.~\eqref{eq:Ipoly} and
\eqref{eq:vertex} from the Euler integrals, and Lemma~\ref{lem:eikonal} for general $n$.
The Lean~4 sources are available at \url{https://etc.llmstest.com/notes/lean/}. They consist of
two files: \texttt{DysonChallenge.lean}, with the definitions and the statements of the thirteen
main theorems only, which is the part that has to be read by a person, and \texttt{Dyson.lean},
with all proofs (SHA-256 checksums beginning \texttt{ec198188} and \texttt{80db0ac4}; Lean
v4.36.0-rc2, Mathlib commit \texttt{9d581df}). Lean's comparator tool confirms that the second file proves exactly the statements of
the first, using only the three standard axioms of Lean.

\section*{Data availability statement}

No new data were created or analysed in this study. The Lean~4 source files of the formal
verification described in Sec.~\ref{sec:remarks}, the comparator configuration and its output,
and the files that pin the versions of Lean and Mathlib against which they compile are available
at \url{https://etc.llmstest.com/notes/lean/}.

\begin{acknowledgments}
\emph{AI disclosure statement.} During the preparation of this manuscript the author used
Claude (Anthropic), through Claude Code, in November 2026, to support the development and
checking of the proofs, the writing of the Lean formalization and the drafting of the text, and
in December 2026 for a search of the prior literature, the check of the bibliographic data
against Crossref, and a computer check of the comparison with Ref.~\onlinecite{Karolyi_2015}. The
author reviewed, validated and critically assessed all AI-assisted outputs and takes full
responsibility for the content of the manuscript. The Lean formalization is an additional machine check; the proofs in the paper do not rely on it.

\emph{Conflict of interest.} The author declares no conflict of interest.
\end{acknowledgments}

\appendix

\section{Proof of Wilson's Jacobian}
\label{app:jacobian}

Let $\theta_i=x_i\,\partial/\partial x_i=\partial/\partial\log x_i$. We first show that
\begin{equation}
\det\bigl[\theta_i\log\lambda_j\bigr]_{\substack{1\le i\le n-1\\ 2\le j\le n}}=(n-1)!\;\lambda_1 .
\label{eq:jacobianlambda}
\end{equation}
Let $M$ be the $n\times n$ matrix with entries $M_{ij}=\theta_i\log\lambda_j$. From
$\log\lambda_j=\sum_{k\neq j}[\log x_k-\log(x_k-x_j)]$,
\begin{equation}
M_{ij}=\frac{x_j}{x_j-x_i}\quad(i\neq j),\qquad M_{jj}=-\sum_{k\neq j}\frac{x_j}{x_j-x_k}.
\label{eq:Mentries}
\end{equation}

\emph{Right kernel.} By the sum rule, $\sum_jM_{ij}\lambda_j=\theta_i\sum_j\lambda_j=0$, so
$M\lambda=0$ for the column vector $\lambda=(\lambda_1,\dots,\lambda_n)^{T}$.

\emph{Spectrum.} For $k\ge0$ let $g^{(k)}$ be the row vector $(x_1^k,\dots,x_n^k)$, and let
$p_a=\sum_ix_i^a$. By Eq.~\eqref{eq:Mentries},
\begin{equation}
\bigl(g^{(k)}M\bigr)_j=\sum_{i\neq j}\frac{x_j\,(x_i^k-x_j^k)}{x_j-x_i}
=-\sum_{b=0}^{k-1}x_j^{\,b+1}\sum_{i\neq j}x_i^{\,k-1-b}
=-\sum_{b=0}^{k-1}x_j^{\,b+1}\bigl(p_{k-1-b}-x_j^{\,k-1-b}\bigr),
\end{equation}
that is, since $p_0=n$,
\begin{equation}
g^{(0)}M=0,\qquad g^{(k)}M=(k-n)\,g^{(k)}-\sum_{b=1}^{k-1}p_{k-b}\,g^{(b)}\quad(k\ge1).
\label{eq:triangular}
\end{equation}
The vectors $g^{(0)},\dots,g^{(n-1)}$ are linearly independent (Vandermonde), so
Eq.~\eqref{eq:triangular} shows that $M$ is similar to a triangular matrix with diagonal entries
$0,-(n-1),-(n-2),\dots,-1$. Thus $\det(t-M)=t\prod_{k=1}^{n-1}(t+k)$. In particular $M$ has rank
$n-1$, its left kernel is spanned by $g^{(0)}=(1,\dots,1)$, and its right kernel by $\lambda$.

\emph{Adjugate.} Since $M\adj(M)=\adj(M)M=\det(M)=0$, every column of $\adj(M)$ is a multiple of
$\lambda$ and every row is a multiple of $(1,\dots,1)$; hence $\adj(M)_{jk}=\kappa\,\lambda_j$
for some scalar $\kappa$ and all $j,k$. Taking the trace and using the sum rule,
$\kappa=\operatorname{tr}\adj(M)$, which is the sum of the principal $(n-1)\times(n-1)$ minors
of $M$, i.e.\ $(-1)^{n-1}$ times the coefficient of $t$ in $\det(t-M)$. Therefore
$\kappa=(-1)^{n-1}(n-1)!$.

Now $\adj(M)_{1n}$ is $(-1)^{n+1}$ times the determinant of $M$ with row $n$ and column $1$
deleted, which is the determinant in Eq.~\eqref{eq:jacobianlambda}. Hence that determinant
equals $(-1)^{n+1}\kappa\lambda_1=(n-1)!\,\lambda_1$.

\emph{From the weights to their ratios.} By Eq.~\eqref{eq:u},
$\log\lambda_1=-\log(1+\sum_{k\ge2}e^{u_k})$ and $\log\lambda_j=u_j+\log\lambda_1$, so that
$\partial\log\lambda_j/\partial u_k=\delta_{jk}-\lambda_k$ for $j,k\ge2$. This is the identity
minus a matrix of rank one, with determinant $1-\sum_{k\ge2}\lambda_k=\lambda_1$. Dividing
Eq.~\eqref{eq:jacobianlambda} by this determinant gives Eq.~\eqref{eq:jacobian}.

Wilson's own proof is different: he shows by a symmetry and degree argument that the
determinant \eqref{eq:jacobianlambda} is a constant multiple of $\lambda_1$, and fixes the
constant from the case $\va=0$ of Dyson's identity. The proof above determines the constant
directly.

\bibliography{bib/refs}

\end{document}